\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{wine}{HTML}{78283A}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=wine,
  pdftitle={Five Squarings for an Extremal Odd Polynomial},
  pdfauthor={Samuil Petkov}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\W}{\mathcal W}
\newcommand{\Adm}{\mathcal A}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\poly}{\mathbb R[t]_{\le 16}}
\allowdisplaybreaks[2]
\title{\textbf{Five Squarings for an Extremal Odd Polynomial}}
\author{Samuil Petkov}
\date{30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Among odd polynomials of degree at most $33$ mapping $[0,1]$ into
itself, exactly one maximizes the derivative at zero.
Write it as $xh(x^2)$. We show that computing the factor $h$ with
two buffers takes exactly five squarings. Each step squares an affine
function of the two stored values, scales the square and adds
a second affine function. Four steps suffice to reach degree $16$,
but every admissible four-step map loses more than $9/200$ in slope.
Even without the range constraint, the uniform approximation error
on $[0,1]$ exceeds $1/80$. Both bounds persist under coefficientwise
limits, even when the circuit parameters are unbounded.
The lower bounds follow from a relation on six coefficients.
For the upper bound we give a four-step construction for every
monic polynomial of degree eight.
\end{abstract}


\section{How many squarings does the optimal slope cost?}

For a real matrix $B$, the update $B\mapsto g(BB^\top)B$
acts on each singular direction by the scalar map
$F_g(x)=xg(x^2)$. Suppose $F_g$ takes $[0,1]$ into itself.
For a small positive singular value $x$, the ratio $F_g(x)/x$
is close to $g(0)=F_g'(0)$. We ask how large this ratio can be
in the limit as $x$ tends to zero, and how much the answer
changes if we have room for just two intermediate polynomials.

Write $\poly$ for the space of real polynomials of degree at most $16$.
Each odd polynomial of degree at most $33$ has a unique representation
$F_g$ with $g\in\poly$. Call $g$ \emph{admissible} if
\[
  g\in\Adm=\{p\in\poly: 0\le F_p(x)\le1\text{ for all }x\in[0,1]\}.
\]
Initially the two buffers contain $t$ and any polynomial of degree
at most one. A \emph{write} keeps either one of the current buffers
$u,v$ and replaces the other by
\begin{equation}\label{eq:write}
       a S^2+T,\qquad
       a\in\R,\qquad S,T\in\operatorname{span}_{\R}\{1,u,v\}.
\end{equation}
Both $S$ and $T$ can use the old contents. Let $\W$ be the set of
polynomials written at the fourth step. The largest degree
at most doubles at each step, and repeated squaring gives $t^{16}$.
We take the closure $\overline{\W}$ in the $17$ real coefficients
of $g$. This permits limits along sequences with unbounded circuit
parameters. We count only the steps used to compute $g$ from $t$.
For matrices the final multiplication by $B$ is a separate operation.

\begin{theorem}\label{th:main}
There is a unique $h\in\Adm$ maximizing $F_h'(0)$.
Every $g\in\Adm\cap\overline{\W}$ satisfies
\begin{equation}\label{eq:slope}
       F_g'(0)+\frac{9}{200}<F_h'(0).
\end{equation}
Every $g\in\overline{\W}$, with no admissibility requirement, satisfies
\begin{equation}\label{eq:uniform}
       \|F_g-F_h\|_{\infty,[0,1]}>\frac{100001}{8000000}.
\end{equation}
Consequently $\inf_{g\in\W}\|F_g-F_h\|_{\infty,[0,1]}>1/80$.
\end{theorem}

The maximum slope is about $27.813791$. In particular, even the best
admissible four-write limit has slope below $27.768792$.
We do not know the exact size of the loss.

\begin{theorem}\label{th:cost}
Computing $h$ by \eqref{eq:write} takes exactly five writes.
\end{theorem}

Two features of the answer are worth distinguishing. The degree
of $h$ accounts for four writes. The fifth is needed because of
how the coefficients depend on one another. The construction in
Section~\ref{sec:five} uses the fact that $h$ is a scaled square
of a polynomial of degree eight.

Without the range constraint, the constant factor $g=M$
gives any prescribed slope $M$. The uniform bound still applies
because it measures the error over the entire interval.

\paragraph{Related work.}
The polar factor of a full-rank matrix has all its singular values
equal to one \cite[Chapter~8]{higham}. In the Muon optimizer
\cite{muon}, a few polynomial steps approximate this operation.
Polar Express \cite{express} chooses polynomials to control the
error across a range of singular values. Our slope objective
measures the amplification of inputs close to zero.

Grishina, Smirnov and Rakhuba \cite[Section~4 and Appendix~G]{gsr}
study slope maximization for odd polynomials that preserve an
interval about one and satisfy $p(x)\ge x$ for $0\le x\le1-\delta$.
In their
equation~(5), set $d=17$ and formally take $\delta=1$. The change
of variables $p(x)=2F_g(x/2)$ gives exactly our problem, with
$p'(0)=F_g'(0)$. Their Proposition~4.1 assumes $0<\delta<1$.
We use the signed interpolation argument from their Appendix~G
and keep the individual terms to quantify the cost of the circuit
constraint.

Du and Su \cite[Sections~3.1 and~5]{ds} propose adding a slope
criterion to the design of polynomial circuits for orthogonalization.
In a two-buffer step of their algorithm the destination cannot be
a factor, so both factors are the surviving buffer. This is a
special case of \eqref{eq:write} with the unused second buffer
initially set to zero. Section~\ref{sec:strict} explains why this
distinction matters even if one allows more steps.

Our question concerns one polynomial in exact real arithmetic.
In fact, the slope maximizer sends eight positive inputs to zero.
A large initial slope alone therefore gives no guarantee that a
polar iteration will work well.

A separate question is how much a prescribed polynomial costs
to evaluate. Paterson and Stockmeyer \cite{ps} count products
involving two nonscalar operands. Sastre and Ib\'a\~nez \cite{si}
give schemes that exploit the coefficients of the polynomial
to reduce the number of matrix products.
Jarlebring and Lorentzon \cite[Section~4.1, Theorem~4.2]{jl} determine the
dimension of the polynomial family for a fixed number of
matrix multiplications in a more general evaluation model.
A dimension count alone cannot decide whether a particular
maximizer belongs to the closure of a family. We find a relation
that holds on the entire closure, then show that each violation
of a proposed bound forces the relation to fail.

\section{A relation on six coefficients}\label{sec:relation}

For $g\in\poly$, let $a,b,c,d,e,f$ denote its coefficients from
degree $16$ down to degree $11$, including any leading zeros. Put
\begin{equation}\label{eq:H}
\begin{aligned}
 H(g)={}&2048a^4f-1536a^3(be+cd)\\
       &+1344a^2(b^2d+bc^2)-1232ab^3c+231b^5.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:H}
Every $g\in\overline{\W}$ satisfies $H(g)=0$.
\end{lemma}
\begin{proof}
Immediately before the fourth write the two degrees, in decreasing
order, are at most eight and four. If the output misses degree
sixteen, it also misses degree fifteen. Indeed the squared term
either vanishes or has even degree, and the addend has degree at
most eight. Thus $a=b=0$ in this case.

Suppose the output has degree sixteen. The argument $S$ of the
last square must use the degree-eight buffer with nonzero
coefficient. Solving for that buffer expresses the addend as
$\alpha S+r$, with $\deg r\le4$. Completing the square and
normalizing its argument gives
\[
        g=aQ^2+r_4,\qquad Q\ \text{monic of degree eight},
        \qquad \deg r_4\le4.
\]
Here $Q$ is affine in the two buffers after the third write.
It uses the third output with nonzero coefficient. The other
buffer survived that write, so its contribution to $Q$ can be
absorbed into the affine addend of the third write. Thus $Q$
itself has the form \eqref{eq:write} in buffers of degrees at most
four and two. Repeating the argument gives $Q=B^2+r_2$ with $B$
monic of degree four and $\deg r_2\le2$. The coefficient of $B^2$
is one since $Q$ is monic.

For $\deg P\le k$ define $R_k(P)=z^kP(1/z)$. Reversing the
two identities gives
\[
 R_{16}(g)/a\equiv R_8(Q)^2\equiv R_4(B)^4\pmod{z^6}.
\]
The fourth root with constant term one is unique modulo $z^6$.
Its $z^5$ coefficient vanishes, since $R_4(B)$ has degree
at most four. The binomial expansion gives
\[
 8192a^5[z^5]\big(R_{16}(g)/a\big)^{1/4}=H(g).
\]
This proves the assertion on $\W$. Continuity gives the result
on $\overline{\W}$.
\end{proof}

\section{The seventeen contacts}\label{sec:contacts}

Put $e_i=1$ for even $i$ and $e_i=0$ for odd $i$. We need the
following finite calculation. Section~\ref{sec:certificate}
gives its rational data and proof.

\begin{lemma}\label{lem:contacts}
There exist $h\in\poly$ and points
$0<x_0<\cdots<x_{15}<x_{16}=1$ with
\[
 F_h(x_i)=e_i\quad(0\le i\le16),\qquad
 F_h'(x_i)=0\quad(0\le i<16).
\]
The interior points differ by at most $10^{-18}$ from the
centers in Table~\ref{tab:data}.
\end{lemma}

Since $F_h(0)=0$ and $F_h(1)=1$, its derivative is nonzero
as a polynomial. It is even and has the $32$ distinct roots
$\pm x_i$ for $i<16$. These exhaust its degree. Hence $F_h$
is monotone between successive points in the list
$0,x_0,\ldots,x_{16}$ and takes values in $[0,1]$ throughout.

Set $y_i=x_i^2$. The eight odd indices give double roots
of $h$ at $y_i$, since $F_h'(x_i)=h(y_i)+2y_i h'(y_i)$.
Counting degrees and using $h(1)=1$ now gives
\begin{equation}\label{eq:h}
 h(t)=\prod_{j=0}^7
        \left(\frac{t-y_{2j+1}}{1-y_{2j+1}}\right)^2 .
\end{equation}

This also identifies the polynomial whose square occurs in
\eqref{eq:h}. Write $W(t)=\prod_{j=0}^7(t-y_{2j+1})$.
A weighted Chebyshev polynomial minimizes the maximum absolute
value after multiplication by a given weight, among monic
polynomials of a prescribed degree \cite[Section~1]{cr}.
Here $t^{1/4}W(t)$ attains its maximum absolute value $W(1)$
at the nine even-indexed nodes $y_i$, alternating in sign.
Any monic polynomial of degree eight with smaller weighted maximum would differ from
$W$ by a polynomial of degree at most seven with at least eight
distinct zeros. Thus $W$ solves the weighted problem on $[0,1]$
for the weight $t^{1/4}$. We call polynomials of degree eight \emph{octics}.

Let $L_i$ be the Lagrange basis polynomials for the $17$ nodes
$y_i$ \cite{bt}. Thus $L_i(y_j)$ is one for $i=j$ and zero otherwise.
Define
\begin{equation}\label{eq:rays}
 w_i=L_i(0)=\prod_{j\ne i}\frac{-y_j}{y_i-y_j},
 \qquad T_i(t)=\frac{L_i(t)}{w_i}
              =\prod_{j\ne i}\left(1-\frac{t}{y_j}\right).
\end{equation}
For $g\in\poly$, interpolation gives
\begin{equation}\label{eq:b}
 b_i=\frac{w_i}{x_i}\big(e_i-F_g(x_i)\big),\qquad
 h-g=\sum_{i=0}^{16} b_iT_i,\qquad h(0)-g(0)=\sum_{i=0}^{16}b_i .
\end{equation}
There are $i$ negative factors in $w_i$. Thus if $g$ is
admissible, all $b_i$ are nonnegative. Equality of slopes
forces them all to vanish and hence $g=h$. This proves the
existence and uniqueness assertion in Theorem~\ref{th:main}.

\section{A five-write evaluation}\label{sec:five}

The eight double roots in \eqref{eq:h} reduce the upper bound
to an evaluation problem for polynomials of degree eight.
We need to recover two polynomials from the last pair of buffers.
The choice of the first quadratic makes this possible.

\begin{lemma}\label{lem:octic}
Every monic real polynomial $W$ of degree eight can be evaluated
in at most four steps of the form \eqref{eq:write}.
\end{lemma}

\begin{proof}
Match the coefficients of $W$ in degrees seven down to four
with those of the square of a monic quartic $B$. Each equation
determines one coefficient of $B$ with multiplier two. Thus
\[
              W=B^2+R,\qquad \deg R\le3.
\]
We will use the same observation one degree level lower.
If the buffers hold $t$ and a polynomial $u(t)$ of degree two,
then $1,t,u$ form a basis for the polynomials of degree at most two.
We can write any monic
quartic $C$ in one step, since subtracting $(t^2+bt/2)^2$
leaves a quadratic when $b$ is the cubic coefficient of $C$.

If $R$ is quadratic, write $R$ while keeping $t$, then $B$ while
keeping $R$, then $W$. If $R$ is affine or zero, first write
$t^2$, then $B$ while keeping $t$. Again the next write gives $W$.

Suppose now that $R$ is cubic. We seek a combination $D=B+\beta R$
which is even about some point $\tau$. The conditions are
$D'(\tau)=D^{(3)}(\tau)=0$. Eliminating $\beta$ gives
\[
                B'(\tau)R^{(3)}-B^{(3)}(\tau)R'(\tau)=0.
\]
If $r$ is the leading coefficient of $R$, the left side is a
cubic in $\tau$ with leading coefficient $-48r$. Choose a real
root and set $\beta=-B^{(3)}(\tau)/R^{(3)}$. Taylor expansion about
$\tau$ now yields $D=u^2+\lambda u+\mu$ with $u=(t-\tau)^2$.

Put $C=D+R$, another monic quartic. The four successive pairs
of buffers, with the new entry in bold, are
\[
 (t,\mathbf{u})\ \longrightarrow\
 (\mathbf{C},u)\ \longrightarrow\
 (C,\mathbf{D})\ \longrightarrow\
 (\mathbf{W},D).
\]
In the second step $t$ and $u$ are both still available.
The third uses $u$ alone. The fourth recovers $R=C-D$ and
$B=D-\beta(C-D)$ as linear combinations and writes $B^2+R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cost}]
For the monic octic $W$ of Section~\ref{sec:contacts}, \eqref{eq:h} gives
$h=W^2/W(1)^2$. The lemma followed by one scaled square gives
the upper bound. Three writes reach degree at most eight, and
Theorem~\ref{th:main} rules out four.
\end{proof}

\section{Two simplices of possible competitors}\label{sec:simplices}

For the slope bound, suppose $g$ is admissible and its loss in
slope is at most $\delta=9/200$. By \eqref{eq:b},
\begin{equation}\label{eq:first}
 g\in\mathcal S=\conv\{h,\ h-\delta T_i\ (0\le i\le16)\}.
\end{equation}
The weights on $h-\delta T_i$ are $b_i/\delta$. The remaining
weight on $h$ is nonnegative.

For the uniform bound the $b_i$ may have either sign. Let $q_i$
and $\ell_i$ be the integers in Table~\ref{tab:data}. The contact
intervals give
\begin{equation}\label{eq:w}
             \frac{|w_i|}{x_i}\le\frac{100q_i}{100001}.
\end{equation}
We detail this check in Section~\ref{sec:certificate}. If
$\|F_g-F_h\|_{\infty,[0,1]}\le100001/8000000$, then
$|b_i|\le r_i=q_i/80000$. Put
\[
 d_i=\frac{\ell_i}{100},\qquad
 P=h+\sum_{i=0}^{16} r_iT_i,\qquad
 \mu_i=\frac{b_i+r_i}{d_i}.
\]
The translation by $\sum_i r_iT_i$ makes all $\mu_i$ nonnegative.
The chosen edge lengths give
\[
   \sum_i\mu_i\le\sum_i\frac{2r_i}{d_i}
    =\frac{379159}{400000}<1.
\]
Consequently $g=P-\sum_i\mu_i d_iT_i$ belongs to
\begin{equation}\label{eq:second}
  \mathcal U=\conv\{P,\ P-d_iT_i\ (0\le i\le16)\}.
\end{equation}
It remains to show that $H$ is strictly positive on both simplices.
The vertices alone would give little information about the sign of
a general quintic. We next find a convex region on which this
particular quintic is positive.

\section{A quadratic test for positivity}\label{sec:cone}

Translation leaves $H$ unchanged. Indeed, when $a\ne0$, the
fourth-root formula in Lemma~\ref{lem:H} identifies $H(g)/(8192a^5)$
with the coefficient of $s^{-1}$ in the formal Laurent expansion
of $(g(s)/a)^{1/4}$ beginning with $s^4$. Replacing $s$ by
$s+\tau$ preserves this coefficient. Polynomial terms stay
polynomial, and powers $s^{-k}$ with $k\ge2$ contribute only
powers of order $-2$ or lower. The identity extends to $a=0$
by continuity.

We use this freedom to make the coefficient of degree fifteen
small relative to the leading coefficient. For $h$ the shift
that cancels this term is the mean of the eight distinct roots
in \eqref{eq:h}, about $0.51639$. For both simplices we use a
nearby rational value. Set $\tau=517/1000$
and write
\[
  g(s+\tau)=A s^{16}-X s^{15}+c' s^{14}-d' s^{13}
                +e' s^{12}-f' s^{11}+\cdots .
\]
Define four further linear forms by
\begin{equation}\label{eq:forms}
\begin{aligned}
 Y&=c'+\tfrac{24}{25}A,\\
 Z&=d'+\tfrac{11}{1000}A+\tfrac{22}{25}X,\\
 U&=e'-\tfrac{3733}{10000}A+\tfrac45Y,\\
 L&=1536\left(\tfrac{3733}{10000}X-\tfrac{24}{25}d'
                       -\tfrac{11}{1000}Y\right)
          -1344\left(\tfrac{24}{25}\right)^2X-2048f'.
\end{aligned}
\end{equation}
For $v=(X,Y,Z,U)$ put
\[
 Q(v)=16X^2+320Y^2+4096Z^2+36864U^2,\qquad M=AL-Q(v).
\]

\begin{lemma}\label{lem:cone}
The following inequalities define a convex set of polynomials
on which $H$ is strictly positive.
\begin{equation}\label{eq:cone}
 A>0,\quad 100|X|\le13A,\quad100|Y|\le3A,\quad
 200|Z|\le A,\quad M>0.
\end{equation}
\end{lemma}
\begin{proof}
Expanding \eqref{eq:H} in the translated coefficients and
completing two squares gives the identity
\begin{align*}
 H(g)={}&A^3\big[M+(4X+192U)^2+(12Y+64Z)^2\big]\\
 &+X^2\big(\tfrac{1848}{125}A^3-1344 A^2 Z+1232 AXY-231X^3\big)\\
 &+A^2Y^2(176 A-1344 X).
\end{align*}
Under \eqref{eq:cone} the coefficient of $X^2$ in the second
line is bounded below by
\[
 \left(\frac{1848}{125}-\frac{1344}{200}
 -1232\frac{13}{100}\frac{3}{100}
 -231\left(\frac{13}{100}\right)^3\right)A^3>0.
\]
Also $176A-1344X>0$, so the first line alone gives a
strictly positive lower bound.

To prove convexity, consider a convex combination with weights
$\lambda_j$ of points satisfying \eqref{eq:cone}. All the linear
bounds persist. Write $A=\sum_j\lambda_jA_j$ and set
$\theta_j=\lambda_jA_j/A$. These are nonnegative weights
summing to one. Convexity of $Q$ gives
\[
 Q(v/A)=Q\left(\sum_j\theta_j v_j/A_j\right)
 \le\sum_j\theta_j Q(v_j/A_j)
 <\sum_j\theta_j L_j/A_j=L/A.
\]
This is $M>0$ for the combination.
\end{proof}

There are $18$ vertices in each of \eqref{eq:first} and
\eqref{eq:second}. Thus $36$ applications of \eqref{eq:cone}
suffice. For comparison, a direct expansion of $H$ in the
$18$ barycentric coordinates has $\binom{22}{5}=26334$
possible monomials on each simplex.

\section{Rational verification}\label{sec:certificate}

Table~\ref{tab:data} contains all the numerical inputs needed for
the proof. The bounds below use only rational arithmetic.

\begin{table}[tbp]
\centering
\caption{Integer data for the contact equations and the two
simplices. Divide columns two and three by $10^{24}$ to obtain
the centers. The endpoint $x_{16}=1$ is fixed.}
\label{tab:data}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{rrrrr}
\toprule
$i$ & $10^{24}\bar x_i$ & $10^{24}\bar c_i$ & $q_i$ & $\ell_i$\\
\midrule
0 & 57495266729074602184241 & $636728646031139460624363$ & 24564 & 1000 \\
1 & 146903545632568140134408 & $-212533937017024617709233$ & 4477 & 100 \\
2 & 238592679213526435162164 & $127871964977565018920199$ & 1753 & 40 \\
3 & 329038316504604174068641 & $-91718063450359511931723$ & 932 & 20 \\
4 & 416865203680347504931348 & $71737588852038133076960$ & 584 & 20 \\
5 & 501097230450676951669756 & $-59113287197133242273215$ & 405 & 20 \\
6 & 580895963901396657112982 & $50455133111834621513845$ & 302 & 20 \\
7 & 655501585001830971894603 & $-44182341482318685671355$ & 237 & 20 \\
8 & 724218066334151958534081 & $39459301766601484328776$ & 195 & 20 \\
9 & 786410983441593922526012 & $-35803609623495623278988$ & 165 & 5 \\
10 & 841509472094680983350151 & $32918146752753431080230$ & 144 & 4 \\
11 & 889009534164391687400502 & $-30610852102116104466663$ & 130 & 5 \\
12 & 928477613213388209306435 & $28753103907823780142917$ & 119 & 10 \\
13 & 959553965609854969102452 & $-27256727669496389240035$ & 111 & 20 \\
14 & 981955593872438408251570 & $26060686580378824296155$ & 106 & 20 \\
15 & 995478616245189978742280 & $-25123148885221269732232$ & 103 & 10 \\
16 & --- & $512357395447030690319997$ & 52 & 10 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Existence of the contacts}

We first enclose the contact points, then propagate these enclosures
through the interpolation formulas. We use interval arithmetic
\cite{mkc} with rational endpoints, so the checks require no
floating-point rounding assumptions.

Let $C_n$ denote the Chebyshev polynomials of the first kind,
with $C_0=1$, $C_1=x$ and $C_{n+1}=2xC_n-C_{n-1}$. Write
\[
 p_c(x)=\sum_{j=0}^{16} c_j C_{2j+1}(x),\qquad
 z=(x_0,\ldots,x_{15},c_0,\ldots,c_{16}).
\]
The $33$ components of $G(z)$ are $p_c(x_i)-e_i$ for
$0\le i\le16$, followed by $p_c'(x_i)$ for $0\le i<16$.
Write $J=DG$ and $\bar z$ for the center given by the table.
Use the maximum norm and its induced matrix norm, the largest
absolute row sum. Define the rational matrix
\[
 D=10^{-10}\left\lfloor10^{10}J(\bar z)\right\rfloor
\]
with the floor applied entry by entry. The two computations at
the center give
\begin{equation}\label{eq:checks}
 \|G(\bar z)\|_\infty<10^{-20},\qquad
 D\ \text{invertible},\qquad \|D^{-1}\|_\infty<4/3.
\end{equation}
Here are explicit steps for checking \eqref{eq:checks}.
At each $\bar x_i$ and at $1$, differentiate the recurrence twice,
using
\[
 C'_{n+1}=2C_n+2x C'_n-C'_{n-1},\qquad
 C''_{n+1}=4C'_n+2x C''_n-C''_{n-1}.
\]
In each value row of $J$, the last $17$ entries are $C_{2j+1}$
at the corresponding point. For an interior point the only
possible nonzero entry among the first $16$ is $p_{\bar c}'(\bar x_i)$
in column $i$, counting from zero. The endpoint has zeros there.
For a derivative row replace these entries by $C'_{2j+1}$ and
$p_{\bar c}''(\bar x_i)$, respectively. Reduce $[D\mid I]$ by
taking the first available nonzero pivot in each successive
column, dividing its row by the pivot and clearing the column in
all other rows. The left block reduces to $I$, and every absolute
row sum in the right block is less than $4/3$.

\begin{proof}[Proof of Lemma~\ref{lem:contacts}]
Take $\rho=10^{-18}$ and let $K$ be the closed cube of radius
$\rho$ about $\bar z$. Its node intervals are disjoint, ordered
and interior to $(0,1)$, and $|c_j|<1$ on $K$.
For $k=1,2,3$ we have $\|C_n^{(k)}\|_{\infty,[-1,1]}\le n^{2k}$.
Indeed $C_n'(\cos\theta)=n\sin(n\theta)/\sin\theta$, and the
geometric sum for this quotient expresses $C_n'$ as a nonnegative
linear combination of $C_j$, $j<n$, with coefficient sum $n^2$.
Iteration yields the bounds.

For a derivative row of $J$, the variation in its node entry
is at most $17(33^6+33^4)\rho$, accounting for movement in the
node and in the coefficients. The other entries vary by at most
$17\cdot33^4\rho$ in total. The same bounds suffice for value
rows. Thus for $z\in K$,
\[
 \|J(z)-D\|_\infty
 \le 17(33^6+2\cdot33^4)\rho+33\cdot10^{-10}<3\cdot10^{-8}.
\]
It follows from \eqref{eq:checks} that $z\mapsto z-D^{-1}G(z)$
has Lipschitz constant less than $4\cdot10^{-8}$ on $K$.
It moves the center by less than $2\cdot10^{-20}$, so it
maps $K$ into itself. Its fixed point solves $G(z)=0$.
The odd polynomial $p_c$ at this point has the required form
$F_h$.
\end{proof}

\subsection{Weights and vertex inequalities}

Write $[a_i^-,a_i^+]=[\bar x_i-\rho,\bar x_i+\rho]$ for $i<16$
and set $a_{16}^-=a_{16}^+=1$. Write $[l_i,u_i]=[(a_i^-)^2,(a_i^+)^2]$
for the resulting enclosure of $y_i$. Substitution in
\eqref{eq:rays} gives the following check of \eqref{eq:w}.
For $m_{ij}=\max(l_i-u_j,l_j-u_i)>0$ when $i\ne j$,
\[
 \frac{100001}{100q_i}\frac{|w_i|}{x_i}
 \le\frac{100001\prod_{j\ne i}u_j}
          {100q_i a_i^-\prod_{j\ne i}m_{ij}}
 <\frac{99999}{100000}
 \qquad(0\le i\le16).
\]
The last comparison uses just the two integer columns for
the nodes and the weights.

To check the vertices we keep intervals for the six signed
coefficients $\gamma_k(p)=(-1)^k[t^{16-k}]p$, $0\le k\le5$.
For $h$ use the list of the eight odd-indexed nodes $y_i$,
each repeated twice. For $T_i$ use the list of all $y_j$ with
$j\ne i$. If $E_k$ is the elementary symmetric function on the
chosen list, \eqref{eq:h} and \eqref{eq:rays} give
\[
  \gamma_k(h)=\frac{E_k}{\prod (1-y_j)},\qquad
  \gamma_k(T_i)=\frac{E_k}{\prod y_j},
\]
where each product uses its own list, with multiplicities.
For each numerator evaluate $E_k$ at the lower endpoints and
at the upper endpoints. Start with $(E_0,\ldots,E_5)=(1,0,\ldots,0)$
and for each entry $y$ update $E_k\gets E_k+yE_{k-1}$ in descending
order from $5$ to $1$. All entries are positive. Divide the lower
numerator by the upper denominator and conversely.

Form intervals for the signed coefficients of all $36$ vertices
by \eqref{eq:first} and \eqref{eq:second}. For the second simplex
first form $P$ and then subtract each $d_iT_i$. In any linear
combination, multiply both endpoints by the scalar, take the
smaller and larger products as the new endpoints and add lower
and upper endpoints separately.

For clarity, the signed coefficients of $p(s+\tau)$ are
\[
 \widetilde\gamma_k
   =\sum_{j=0}^k \binom{16-j}{k-j}(-\tau)^{k-j}\gamma_j(p).
\]
They are $(A,X,c',d',e',f')$ in order. Compose this linear map
with \eqref{eq:forms} \emph{before} evaluating the resulting six
linear forms on the coefficient intervals. This preserves the
cancellations in the rational coefficients of each row.

Let $A_-,L_-$ be the lower endpoints and let
$\widehat v=(\widehat X,\widehat Y,\widehat Z,\widehat U)$
use the larger absolute endpoint in each coordinate of $v$.
The following bounds hold at every vertex in the indicated set.
All decimals in the table are exact rational bounds.
\[
\begin{array}{c@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}r}
 \toprule
 & A_- & \widehat X/A_- & \widehat Y/A_- & \widehat Z/A_-
 & (A_-L_--Q(\widehat v))/A_-^2\\
 \midrule
 \mathcal S & >2\cdot10^9 & <0.019 & <0.011 & <0.0025 & >0.003\\
 \mathcal U & >1.7\cdot10^9 & <0.124 & <0.029 & <0.0042 & >0.039\\
 \bottomrule
\end{array}
\]
In particular $L_->0$. Thus $AL-Q(v)\ge A_-L_--Q(\widehat v)>0$,
and all the linear bounds in \eqref{eq:cone} hold as well.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
Lemma~\ref{lem:cone} gives $H>0$ on $\mathcal S\cup\mathcal U$,
whereas Lemma~\ref{lem:H} gives $H=0$ on $\overline{\W}$.
The inclusions in Section~\ref{sec:simplices} rule out a slope
loss at most $9/200$ for admissible limits and a uniform error
at most $100001/8000000$ for any limit. Since $\W$ is nonempty,
its infimum of uniform errors is at least $100001/8000000$,
which exceeds $1/80$.
\end{proof}

For the slope in Section~1, use $C'_{2j+1}(0)=(-1)^j(2j+1)$.
The error bound on the $17$ coefficients gives
\[
 |F_h'(0)-27.813791251479983810532934|\le 289\cdot10^{-18}.
\]

\section{When the squared buffer must survive}\label{sec:strict}

Suppose a step keeps $p$ and replaces $q$ by
\[
                  w=a p^2+b p+c q+d .
\]
This includes the two-buffer case of \cite[equation~(4)]{ds}.
The restriction applies to the square, and we still allow both
old values in the addend. Extra steps cannot recover the optimum
in this model, even if intermediate degrees may exceed sixteen.

\begin{proposition}
Every nonconstant output of the restricted rule has degree $2^k$
for some $k\ge0$. If $k\ge1$, it can be produced in $k$ restricted
steps. In particular, the bounds of Theorem~\ref{th:main} hold for
the coefficient closure of all restricted outputs of degree at most
sixteen, with no bound on the number of steps.
\end{proposition}

\begin{proof}
Set $P_{-1}=0$, $P_0=t$. Consider sequences satisfying
\[
  P_{j+1}=a_jP_j^2+b_jP_j+c_jP_{j-1}+d_j,\qquad a_j\ne0.
\]
Then $\deg P_j=2^j$ for $j\ge0$. We show by induction that both
current buffers lie in $V_r=\operatorname{span}\{1,P_r,P_{r-1}\}$
for some such sequence and some $r$. Initially $r=0$, and one
step from $V_0$ is covered by $P_1=t^2$.

Let $r\ge1$. If $p$ uses $P_r$ with nonzero coefficient, replace
$P_r$ by $p$. This preserves the recurrence and the span.
For $a\ne0$ append $w$ to the sequence, since $q$ is a linear
combination of $1,p,P_{r-1}$. For $a=0$ the pair stays in $V_r$.

Otherwise $p$ belongs to the span of $1,P_{r-1}$. Substituting
the recurrence for $P_r$ gives $w=\alpha P_{r-1}^2+v$ with
$v\in V_{r-1}$. If $\alpha\ne0$, replace $P_r$ by $w$, keeping
both buffers in the new $V_r$. If $\alpha=0$, both buffers already
lie in $V_{r-1}$, so discard $P_r$.

Truncate the sequence at the highest level $k$ used by the output.
The degrees are distinct, so the output has degree $2^k$.
When $k\ge1$, absorb its linear combination into the last
recurrence and compute the sequence, overwriting $P_{j-1}$
at step $j+1$. For $k\le4$ this takes at most four writes.
Constant and affine outputs take at most one. Copying a buffer
with zero square coefficient pads any shorter computation to
four steps of \eqref{eq:write}. The closure claim follows.
\end{proof}

\paragraph{Formal verification.}
Theorem~\ref{th:main} is formalized in Lean~4.37.0 as
\texttt{quantitative\_gaps} in the module \texttt{Paper46CertifiedConclusion}.
The proof encloses a solution in a dyadic cube of radius
$2^{-100}$ and checks the interval bounds on the vertices.
Section~\ref{sec:certificate} gives a separate rational calculation
with shorter input data. Uniqueness of the maximizer identifies
the polynomial in both calculations. Theorem~\ref{th:cost} is formalized
as \texttt{Paper46Five.exact\_cost}. It uses the same maximizer and
proves that a computation with $n$ writes exists exactly when $n\ge5$.
For the restricted rule in Section~\ref{sec:strict},
\texttt{Paper46Tower.compress} gives the shorter computation
and \texttt{Paper46Tower.closure\_subset\_four} proves the inclusion
of coefficient closures. The
\href{https://github.com/SamPetkov/five-squarings}{companion repository}
contains the Lean sources and instructions for checking them.

\paragraph{Use of AI.}
I used OpenAI Codex and Gemini 4 Neon to develop the arguments,
formalize the proofs and prepare the manuscript.

\end{document}